\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Spatial averages in the Edwards-Anderson model with correlated Gaussian disorders},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, disorder chaos, link overlap, ergodic theory, Gaussian noise}}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\pr}{\mathbb P}
\newcommand{\A}{\mathcal A}
\newcommand{\HH}{\mathcal H}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Spatial averages in the Edwards--Anderson model\\with correlated Gaussian disorders}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026\\[4pt]\small\DOI{10.5281/zenodo.25130236}}
\begin{document}
\maketitle
\begin{abstract}
Take a fixed number of zero-field Edwards--Anderson systems in a cube with free boundary conditions. The standard Gaussian couplings on each edge have a positive definite correlation matrix across systems, and the edges are independent. Draw one configuration per system, independently given the couplings. We prove that the spatial average of every bounded local observable of all the couplings and configurations converges in mean square to a deterministic limit, in every dimension and at arbitrary fixed positive temperatures. In particular the link overlap concentrates about a deterministic function of the disorder correlation. The variance here includes the disorder. Two arguments give the result. Resampling the couplings in a growing box identifies the joint local limit. A Gaussian construction with three correlated fields proves weak mixing of this limit. The latter argument applies to weakly mixing extensions of Gaussian vector fields coupled across systems by a nonsingular Gaussian law independently at each site.
\end{abstract}

\section{One sample from each system}

Let $\Lambda_L=\{1,\ldots,L\}^d$, $V_L=L^d$, $d\ge1$. Denote an undirected nearest-neighbor edge by $e=xy$ and put $X_e(S)=S_xS_y$ for spins $S_x\in\{-1,1\}$. On each edge take a centered Gaussian vector $(J_e^1,\ldots,J_e^k)$ with unit variances and positive definite correlation matrix $R$, independently over edges. Fix $0<\beta_a<\infty$ for $1\le a\le k$. Given the couplings, draw the $S^a$ independently with free boundary probabilities proportional to
\[
 \exp\left(\beta_a\sum_{e\subset\Lambda_L} J_e^a X_e(S^a)\right).
\]
The systems may have the same temperature. With two systems the assumption on $R$ is simply $-1<r<1$ for the correlation $r$.

The following infinite-volume law will specify the answer. Draw the full coupling fields on $\Z^d$ with the same edge law. For each system separately let $\rho^a_{J^a}$ be the conditional spin distribution in the unique stationary law of one coupling field and a Gibbs sample \cite[Theorem 1]{stationary}. The Gibbs condition prescribes the same exponential weight inside any finite set, including the edges crossing its boundary, with the exterior spins fixed. Write
\begin{equation}\label{law}
 \nu_R(dJ,dS)=\pr_R(dJ)\prod_{a=1}^k\rho^a_{J^a}(dS^a).
\end{equation}
Here $\pr_R$ is the product over edges. All probability spaces of fields have standard Borel coordinates. Equality of conditional laws is understood almost surely.

\begin{theorem}\label{main}
Let $f$ be any bounded measurable function of finitely many couplings and spins across the $k$ systems. Write $f_x$ for its translate by $x$, and $I_L$ for the anchors $x\in\Lambda_L$ at which all required sites and edges lie inside the cube. Then
\begin{equation}\label{mainclaim}
 \lim_{L\to\infty}\E\left|\frac1{V_L}\sum_{x\in I_L} f_x-\nu_R(f)\right|^2=0 .
\end{equation}
The same holds with the conditional means of $f_x$ given all the couplings in place of $f_x$. The law $\nu_R$ is weakly mixing under translations, that is, its independent square is ergodic.
\end{theorem}

For example, take one local spin pattern per system. The average of the product of their indicators measures the frequency of simultaneous occurrence. At each anchor the conditional mean of this product is the product of the corresponding finite-volume Gibbs probabilities. The assertion includes fluctuations in these probabilities from one realization of the couplings to another.

For $k=2$ put $e_i=\{0,\mathbf e_i\}$ for the positive coordinate directions, and write $b^a_i(J^a)=\rho^a_{J^a}(X_{e_i})$. Define the site and link overlaps, both per site, by
\[
 U_L=V_L^{-1}\sum_{x\in\Lambda_L}S_x^1S_x^2,\qquad
 Q_L=V_L^{-1}\sum_{e\subset\Lambda_L} X_e(S^1)X_e(S^2).
\]
\begin{corollary}\label{overlap}
For $|r|<1$, in mean square,
\begin{equation}\label{link}
 U_L\longrightarrow 0,\qquad
 Q_L\longrightarrow q(r)=\sum_{i=1}^d\E[b^1_i(J^1)b^2_i(J^2)] .
\end{equation}
At equal temperatures $q(r)$ has an odd power series with nonnegative coefficients, a positive linear coefficient and coefficient sum $\sum_i\E b_i^1(J^1)^2$.
\end{corollary}

In particular at equal temperatures and fixed $0<r<1$ the limiting link overlap is positive while the site overlap vanishes. We take volume to infinity at a fixed correlation strictly between $-1$ and $1$. We obtain no uniform estimate up to equal disorders. Equality of the limits obtained by setting $r=1$ first and by sending $r$ to one last would require a separate argument. The result leaves the question of site order at common disorder open.

\paragraph{Related work.}
Chatterjee \cite[Theorems 1.6 and 1.7]{chat} obtained a positive lower bound for the expected link overlap under Gaussian perturbation and a bound on its thermal variance. Chen and Panchenko \cite[Theorem 1 and Example 4]{cp} treated the thermal variance for different temperatures and external fields. The additional term needed for concentration about a deterministic limit is the variance of the conditional mean over the disorder. For the site overlap Chen, Kim and Sen \cite[Theorem 1.3]{cks} give quantitative bounds in a broader class of short-range models. Our site conclusion illustrates the general theorem. For the ordinary link expectation on Gaussian squares at equal temperatures see also \cite[Theorem 7]{recovery}. Read \cite[Section VII]{read} discusses the distinction between constancy of overlaps and ergodic properties of replicas at common disorder.

\paragraph{Proof outline.}
The one-system input is the stationary law, its mixing property and a concentration estimate with fixed boundary spins from \cite{stationary}. Two separate questions remain. First, two systems in the same large box could retain dependent choices of Gibbs states even after conditioning on the full limiting couplings. We show in Sections~\ref{resample} and~\ref{factor} that these choices cannot affect the law of one sample from each system. A local state mean decomposes into its average at fixed disorder and a remainder that uses arbitrarily many coupling coordinates. Independent Gaussian innovations remove the contribution of this remainder to cross expectations. Second, even the conditionally independent law \eqref{law} requires an ergodicity proof. Section~\ref{join} shows that a nonconstant invariant would persist at a smaller correlation. A finite number of iterations reaches independent bases. Section~\ref{finish} applies both results to the spatial averages.

\section{What survives resampling a growing box}\label{resample}

Consider one system and suppress its index. Let $\kappa_J$ be a translation-covariant distribution on Gibbs measures $\Gamma$. We require covariance under changes of finitely many couplings. For each fixed finitely supported vector $s$,
\begin{equation}\label{tilt}
 \kappa_{J+s}=(L_s)_\#\kappa_J,\qquad
 L_s\Gamma=\frac{\exp(\beta s\cdot X)}{\Gamma(\exp(\beta s\cdot X))}\Gamma
\end{equation}
for almost every $J$. Here the subscript $\#$ denotes the image measure. These transformations compose by addition. Such a kernel is called a metastate. Its mean is $\rho_J$ by \cite[Theorem 1]{stationary}. Write $\mathcal H=L^2(J,\Gamma)$ for the joint law with standard product Gaussian disorder.

For any finite edge set $B$, write $J_B$ for the vector on $B$ and also for its extension by zero. Use coordinates
\begin{equation}\label{coords}
 J_B,\qquad D_B=(J_{B^c},L_{-J_B}\Gamma).
\end{equation}
They are independent. Indeed, disintegrate over $J$ and apply \eqref{tilt} to two values $x,x+s$ on $B$. The conditional laws of the transported measure at zero agree at these values for almost every $(J_{B^c},x,s)$ by Fubini, since $x$ has a positive density. Changing variables from $(x,s)$ to $(x,x+s)$ makes the assertion immediate. This argument uses no prescribed value of the kernel at zero disorder on $B$.

Let $P_e$ average the single Gaussian coordinate at edge $e$ while keeping $D_{\{e\}}$ fixed. For $e\in B$ this is ordinary integration in $J_e$ in \eqref{coords}, keeping the other coordinates fixed. In particular all these orthogonal projections commute. Let $\A$ be the intersection of the completed fields $\sigma(D_{\{e\}})$ over all edges. The fields $\A$ and $\sigma(J)$ are independent. Indeed a bounded such variable is unchanged by $\prod_{e\in B}P_e$, hence is measurable in $D_B$, for every finite $B$. Also $\A$ is preserved as a field under lattice translations.

\begin{lemma}\label{decor}
For every bounded spin cylinder $F$,
\[
 \E[\Gamma(F)\mid J,\A]=\rho_J(F).
\]
\end{lemma}

\begin{proof}
Sample $S$ from $\Gamma$. For a bounded local $f(J,S)$ Lipschitz in its coupling coordinates, put $f_x$ for its translates. Let $w_x$ be the translates of a real $\A$-measurable $w$ bounded by one. We show that
\begin{equation}\label{weighted}
 \E[w f(J,S)]=\E[w]\E[f(J,S)] .
\end{equation}
For a cube with prescribed exterior signs $\tau$, let $\mu^\tau_{L,J}$ be the Gibbs law inside. Take $I_L$ as before, so that all coupling arguments of $f_x$ are internal. In the joint law of Gaussian disorder and this pinned sample the mean $c_L$ of $\sum_{x\in I_L} w_x f_x$ for fixed weights is independent of the pins. The fixed-pin estimate \cite[Section 3, equation (5) and its proof]{stationary} gives, for deterministic weights of modulus at most one and $t>0$,
\[
 \E_J\mu^\tau_{L,J}\exp\left(\pm t\left(\sum_{x\in I_L} w_x f_x-c_L\right)\right)
 \le \exp(C_f t^2 V_L).
\]
In fact the sampled spins are independent fair signs, independent of the gauged couplings $J_{xy}S_xS_y$. The latter have a unit strongly log-concave density. This gives the estimate for arbitrary fixed weights by Lipschitz concentration in the gauged couplings and bounded differences in the spins.

With $b_L=O(L^{d-1})$ exterior neighbors, sum over the two signs of the deviation and all $2^{b_L}$ pins and use Jensen's inequality. It follows that
\[
 \E_J\max_\tau\mu^\tau_{L,J}
 \left|\sum_{x\in I_L} w_x f_x-c_L\right|
 \le (b_L+1)(\log 2)/t+C_f t V_L=o(V_L)
\]
on taking $t=L^{-1/2}$. The estimate holds after averaging over the weights since their joint law is independent of $J$. Conditional on $J,\Gamma$ the Gibbs property bounds the same absolute error by the maximum over pins. The expectation of $c_L$ over the weights is $\E[w]$ times the centering for unit weights. Apply the estimate also with unit weights and use stationarity and $|I_L|/V_L\to1$ to obtain \eqref{weighted}. Taking products of a spin cylinder with bounded Lipschitz functions of finitely many couplings, then using density and independence of $J$ and $\A$, proves the lemma.
\end{proof}

In the coordinates \eqref{coords}, let $P_{B,\le n}$ project onto functions involving at most $n$ distinct Gaussian coordinates in $B$. More precisely it is the sum over $A\subset B$, $|A|\le n$, of the mutually orthogonal projections
\[
 \prod_{e\in A}(1-P_e)\prod_{e\in B\setminus A}P_e.
\]
The order of the polynomial in any individual coordinate is unrestricted.

\begin{theorem}\label{escape}
If $g\in\HH$ satisfies $\E[g\mid J,\A]=0$, then for every fixed $n$ and every finite exhaustion $B\uparrow E$ of the edge set,
\begin{equation}\label{esc}
 \|P_{B,\le n}g\|_2\longrightarrow0 .
\end{equation}
This applies in particular to $v(J)(\Gamma(F)-\rho_J(F))$ for bounded measurable $v$ and bounded spin cylinders $F$.
\end{theorem}

\begin{proof}
First fix a finite $A$. The range of the decreasing limit of $\prod_{e\in B\setminus A}P_e$ consists of functions $h$ fixed by every $P_e$ off $A$. Such an $h$ is measurable in $(J_A,\A)$. To see this, expand $h$ in a bounded countable orthonormal basis of functions of $J_A$ in the product coordinates \eqref{coords} for $A$. For a basis element $p$ the coefficient is $\prod_{e\in A}P_e(hp(J_A))$. This is fixed by the projections in $A$ and also by all those outside $A$ by commutation. Thus every coefficient belongs to $\A$.

For clarity, give a random subset of edges its finite-set probabilities by assigning mass
\[
 \left\|\prod_{e\in A}(1-P_e)\prod_{e\in B\setminus A}P_e\,g\right\|_2^2
\]
to intersection $A$ with $B$. These define a finite measure of mass $\|g\|_2^2$ by orthogonality, consistency and countable product extension. The mass on subsets of any given finite $A$ vanishes by the preceding paragraph and the hypothesis on $g$. Here the strong limit of decreasing orthogonal projections projects onto their common range. There are countably many finite sets. Thus the mass of sets with at most $n$ elements in $B$ decreases to zero, as claimed. The application follows from Lemma~\ref{decor}.
\end{proof}

\section{Separating the choices of Gibbs measures}\label{factor}

Now let the $k$ systems have a joint stationary kernel of Gibbs measures $(\Gamma^1,\ldots,\Gamma^k)$ given the coupling fields. The joint version of \eqref{tilt} requires covariance under each vector of displacements $(s^1,\ldots,s^k)$ of finite support, with the corresponding tilt applied separately in each system. We allow dependence of all the choices. Each marginal, after averaging out the other systems given its own disorder, satisfies \eqref{tilt}. Indeed one can shift the other couplings along with $J^a$ by their Gaussian regression on the displacement of $J^a$. This transports their conditional distribution correctly and gives \eqref{tilt} after integration.

\begin{theorem}\label{separate}
Draw one sample from each of the chosen measures independently given those measures and all the couplings. The joint law of the couplings and samples is \eqref{law}. More precisely,
\begin{equation}\label{conditional}
 \E[\Gamma^a(F)\mid J^1,\ldots,J^k,(\Gamma^b)_{b\ne a}]=\rho^a_{J^a}(F)
\end{equation}
for every bounded spin cylinder $F$.
\end{theorem}

\begin{proof}
Take $a=1$ and $k\ge2$. Put $g=v(J^1)(\Gamma^1(F)-\rho^1_{J^1}(F))$ as in Theorem~\ref{escape}. It suffices to test against any bounded function $h$ of the other coupling fields and their measures. For each finite $B$, the joint analogue of \eqref{coords} gives independence of the entire Gaussian block from the tuple of all $D_B^a$. The proof is the same, using the positive joint density. Conditional on the tuple, $g$ is a function of $J_B^1$ alone, and $h$ of the other Gaussian entries alone.

Let $\theta$ be the standard deviation of the linear regression of $J_e^1$ on the other entries at a single edge. Positive definiteness gives $\theta<1$. For a standard normal $U$ whose conditional distribution given a Gaussian vector is normal of mean $\theta W$ and variance $1-\theta^2$, the normalized Hermite polynomial of order $j$ has conditional mean $\theta^j$ times the same polynomial of $W$ for $\theta>0$. This follows by integrating the generating function $\exp(tU-t^2/2)$. At $\theta=0$ all positive orders vanish. Across edges these conditional expectations tensorize, and the products in the independent standard normals $W_e$ are orthonormal. For background on Gaussian maximal correlation and tensorization see \cite[Theorems 1.1.19 and 1.2.6]{peyre}. On the part involving more than $n$ edges the conditional expectation has norm at most $\theta^{n+1}$ times the original norm. This gives
\[
 |\E[gh]|\le
 \big(\|P_{B,\le n}g\|_2+\theta^{n+1}\|g\|_2\big)\|h\|_2 .
\]
Indeed one applies the expansion with the transported tuple fixed, then Cauchy--Schwarz over that tuple. The projected function is exactly the marginal projection since its coefficients use only $D_B^1$. Let $B$ exhaust the edges and then $n$ tend to infinity. By \eqref{esc} the expectation is zero. Testing rectangles gives \eqref{conditional}. Successive conditioning now factors every product of one cylinder mean per system given all the couplings.
\end{proof}

In particular this argument does not require the choice of each measure to be determined by its own couplings. The conditioning in \eqref{conditional} includes the measures chosen in all the other systems.

\section{Weak mixing over correlated Gaussian bases}\label{join}

We give an ergodic argument independent of the Gibbs model. A stationary extension of a field $X$ consists of a stationary pair $(X,A)$, with a measurable shift action on the additional variable $A$. Write $\mu_x$ for its conditional distribution given $X=x$. All spaces are standard Borel. Given a joining of the base fields $X,Y$, we use its relatively independent extension \cite[Section 16]{jr} to $(X,A),(Y,B)$, drawing $A,B$ independently with kernels $\mu_X,\nu_Y$.

\begin{theorem}\label{lifting}
Suppose $X,Y$ have iid standard Gaussian vector coordinates on $\Z^d$, of possibly different finite dimensions. At each site couple the two vectors by a jointly Gaussian law with cross covariance $C$ of operator norm $r<1$, independently over sites. If both extensions are weakly mixing, their relatively independent extension of this joining is weakly mixing.
\end{theorem}

\begin{proof}
We first prove ergodicity. We use the elementary fact that adjoining an independent iid field to a stationary system creates no additional invariant functions. Indeed for products of a bounded system function and a centered iid-field cylinder the spatial averages converge to zero in $L^2$, by independence for disjoint translates of the cylinder. These products span a dense subspace orthogonal to the original system. The assertion follows by projecting onto invariant functions. In particular, when a Gaussian base field is adjoined conditionally on another by linear regression plus independent iid noise, the same assertion holds if the original system includes the conditioning field.

Suppose there is a bounded, real, centered, nonzero invariant $F(X,A,Y,B)$. Abbreviate it by $F_{xy}(a,b)$. The integral in $a$ against $\mu_x$ is invariant on $(X,Y,B)$, hence constant by the preceding fact and ergodicity of $(Y,B)$. The constant is zero. Consider the kernel
\[
 D_{xy}(b,b')=\int F_{xy}(a,b)F_{xy}(a,b')\,\mu_x(da).
\]
It is invariant on the system formed by $Y$ and two conditionally independent $B,B'$ with law $\nu_Y$, extended by $X$ given $Y$. It follows that $D_{xy}(b,b')=D_y(b,b')$ almost surely. We have used no ergodicity of the two copies over $Y$. Moreover
\begin{equation}\label{gram}
 \E\int D_Y(b,b')^2\,\nu_Y(db)\nu_Y(db')>0 .
\end{equation}
Otherwise testing $D_{xy}$ against $v(b)v(b')$ gives zero squared norm for the integral of $F_{xy}(a,b)v(b)$ in $b$. A countable family of indicators generating a determining algebra forces $F=0$.

We now construct another joining. At each site couple standard Gaussian vectors $X,X',Y$ so that
\[
 \E[XY^{\mathsf T}]=\E[X'Y^{\mathsf T}]=C,\qquad
 \E[XX'^{\mathsf T}]=sI.
\]
For $0\le s<1$ this is possible with positive definite joint covariance whenever $1+s>2r^2$. Indeed take the Schur complement of the $Y$ block and use the sum and difference of the first two vectors. The resulting blocks are $(1+s)I-2CC^{\mathsf T}$ and $(1-s)I$. Draw the triples independently over sites and lift using independent conditional samples $A,A',B$. The function
\[
 G=\int F_{XY}(A,b)F_{X'Y}(A',b)\,\nu_Y(db)
\]
is invariant and centered by integration in $A$. Squaring and integrating first in $A,A'$ gives $\E G^2$ equal to the positive quantity in \eqref{gram}, since both kernels in the product equal $D_Y$. Conditional on $X,X'$, the middle field $Y$ is a linear regression plus independent iid noise, independent of $A,A'$ given $X,X'$. Consequently $G$ is measurable in $(X,A,X',A')$. This gives a nonzero centered invariant for two copies of the first extension at correlation $s$.

Take $s=r^2$ and repeat. After finitely many steps the current correlation has square less than $1/2$, and then $s=0$ is permitted. We have produced a nonconstant invariant on the independent square of the first extension, a contradiction.

For weak mixing apply the ergodicity assertion to two independent copies grouped by side. Each side is weakly mixing, and the block diagonal cross covariance still has norm $r$. We recall why finite independent powers preserve weak mixing. For a centered $f$ the cube average of the squared absolute correlations with any $g$ tends to zero by the mean ergodic theorem applied to $f\otimes\overline f$ and $g\otimes\overline g$ on the independent square. For a centered elementary tensor with one centered factor the same conclusion follows by bounding the remaining correlations. Linear combinations and density give the assertion for independent powers, and the same argument on their squares gives ergodicity of those squares.
\end{proof}

The theorem applies successively to any positive definite Gaussian coupling of $k$ standard vector fields that is iid over sites. Group the first $k-1$ bases as one and whiten their joint vector by an invertible linear transformation. The cross covariance with the last vector has norm strictly below one by positive definiteness. Apply the theorem by induction. For edge fields on the lattice group the $d$ outgoing edges at each site.

\section{From local limits to spatial averages}\label{finish}

\begin{proof}[Proof of Theorem~\ref{main}]
The stationary law for each system is mixing by \cite[Section 5]{stationary}, hence weakly mixing. Thus $\nu_R$ is weakly mixing by Theorem~\ref{lifting} and the preceding induction.

Root the finite systems at one uniformly chosen site, shifting every field by that site. Extend the disorder outside the cube by independent edge vectors with the same law. Extend the finite Gibbs measures to the whole lattice by fixing the missing spins to plus. Retain the shifted measures as random variables as well as the couplings. These joint laws are tight since the coupling marginal is fixed and probability measures on the compact spin space form a compact space. Any subsequential limit is stationary by the vanishing boundary fraction. Its random measures are Gibbs almost surely. Indeed for a fixed finite region, the conditional expectation identities tested against exterior cylinders pass to the limit since the finite-region kernels are continuous in their finitely many couplings and exterior spins. One can pass the expectations of the squared discrepancies of these identities for the random measures, then use countably many cylinder tests.

Such a limit kernel satisfies the joint covariance in Section~\ref{factor}. For fixed finite displacements $s_e\in\R^k$ the map adding them to the disorder and tilting the corresponding measures is continuous. If all affected edges are internal, its image law conditional on the root position is the original law there multiplied by
\[
 \exp\left(\sum_e s_e^{\mathsf T}R^{-1}J_e
              -\tfrac12\sum_e s_e^{\mathsf T}R^{-1}s_e\right).
\]
The exceptional root fraction tends to zero. The multiplier has bounded second moment, so the identity passes to the limit by truncation. Disintegrating proves the claimed covariance for each fixed displacement. Thus upon drawing one conditionally independent sample per measure the limit is always $\nu_R$ by Theorem~\ref{separate}. Sampling preserves convergence on bounded continuous local tests by continuity of finite spin probabilities. This proves convergence of the uniformly rooted sample law without subsequences.

For a bounded continuous local $f$ let $f^{(m)}$ average its translates over a cube of side $m$. For fixed $m$ averaging $f^{(m)}$ instead of $f$ over the large cube changes the average by $o(1)$ uniformly, counting missing anchors as a boundary error. Jensen's inequality and rooted convergence give
\[
 \limsup_{L\to\infty}\E\left|V_L^{-1}\sum_{x\in I_L} f_x-\nu_R(f)\right|^2
 \le \nu_R\left(\left|f^{(m)}-\nu_R(f)\right|^2\right).
\]
The right side tends to zero by ergodicity. A bounded measurable local $f$ can be approximated for each of the finitely many spin patterns in $L^2$ of the local Gaussian vector by bounded continuous functions. The sum of their squared errors over patterns controls the expected squared error under every coupling of these spins with that Gaussian vector. Jensen's inequality thus extends the result to $f$, and also proves the assertion about conditional expectations.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{overlap}]
Use the site product and the sum of the outgoing bond products in \eqref{mainclaim}, discarding $O(L^{d-1})$ boundary terms. The single-system conditional spin law is symmetric by uniqueness, giving the site result. Conditional independence gives \eqref{link}.

At equal temperatures write $b_i$ for the common function. If $b_{i,n}$ is its orthogonal projection on Hermite polynomials of total degree $n$ in the full disorder, then
\[
 q(r)=\sum_{n\ge0} r^n\sum_i\|b_{i,n}\|_2^2 .
\]
This follows by the same Gaussian identity as in Section~\ref{factor} and finite-coordinate approximation. The coefficient sum follows by Parseval. The change $J\mapsto-J$, $S_x\mapsto(-1)^{\sum_j x_j}S_x$ preserves the stationary joint law by uniqueness and spin symmetry, so $b_i$ is odd. Finally for a metastate from the rooted construction,
\[
 \E[J_{e_i}b_i(J)]=
 \beta\,\E[1-\Gamma(X_{e_i})^2]>0.
\]
Indeed change $J_{e_i}$ by a constant and differentiate \eqref{tilt} after averaging, using the Gaussian density ratio and the bounded derivative of the tilted mean. At finite temperature the single-site conditional probabilities are strictly between zero and one. This proves strict positivity at degree one.
\end{proof}

\end{document}